\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\A}{\mathsf A}
\newcommand{\BB}{\mathsf B}
\newcommand{\C}{\mathsf C}
\newcommand{\DD}{\mathsf D}
\newcommand{\supply}{\mathop{\mathrm{dist}}}
\newcommand{\sgn}{\mathop{\mathrm{sgn}}}
\title[Simultaneous cut-optimal Kolakoski matchings]{Simultaneous Cut-Optimal Matchings on Two Scales of the Classical Kolakoski Sequence}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\begin{document}
\begin{abstract}
We study two signed inventories attached to the same initialized Kolakoski word: the ordinary letter discrepancy and the difference between its values on two successive run-length scales, with a normalization that gives a three-colour integer inventory. Two colours of the second inventory can be identified with opposite signs at specified ordinary letter positions. We determine the pointwise greatest shared-edge profile on each finite even prefix, subject to cut optimality in both inventories and odd lengths for real ordinary edges. We then construct a single pair of complete infinite matchings that are individually cut-optimal and attain the universal lower bound on their combined unshared crossing count up to a uniformly bounded error. If \(B(n)\) is the sum of the first \(n\) letters and \(D(n)=2B(n)-3n\), this count is
\(\frac23|D(B(2t))|+O(1)\) at every even cut \(2t\). The infinite construction uses a uniform supply of literal pure pairs and a closing rule preventing any endpoint from escaping to infinity. This is an optimization theorem for the two actual inventories, not a proof that the discrepancy is sublinear.
\end{abstract}
\maketitle

\section{Introduction}

The classical Kolakoski sequence \(K=122112122122\cdots\) is an infinite word over \(\{1,2\}\) that equals its list of maximal run lengths and starts with \(1\). Its early history is due to Oldenburger \cite{oldenburger} and Kolakoski \cite{kolakoski}; see also Nilsson \cite{nilsson} for bounds on letter frequencies and an account of the run-length transducer. The ordinary half-density problem asks whether the discrepancy between the two symbols is \(o(n)\). Substantial uniform estimates on the discrepancy of long smooth words are known, but the half-density question remains open.

Our earlier work \cite{liu2026} proves local discrepancy and interval-moment results, in particular a positive unmatched density for opposite-letter partial matchings with a fixed upper bound on edge lengths. Here edge lengths are not bounded, and we study a different, precise optimization problem on this one word. In the first inventory each letter carries its usual signed discrepancy. In the second, a signed integer is associated with each consecutive pair of letters, using the discrepancy on the image of that pair under the run-length expansion. Splitting this second inventory into three colours makes it possible to identify two of its atoms at each pure pair with actual ordinary letters, with the signs reversed. A matching in either inventory pairs opposite signs. We seek two matchings that simultaneously minimize crossings in their respective inventories, while using as many of the \emph{same} edges as possible under the specified identification.

The usual one-dimensional transport identity gives the smallest possible crossing count for each inventory separately; compare the distribution-function formula of Vallender \cite{vallender}. In a related but different optimization, Paglino's publicly posted note \cite{paglino} constructs a maximum-cardinality parity matching at all minimum tile heights in a single finite prefix. Its edges join equal-offset sites of identical tile types, whereas our edges pair opposite signed atoms from two prescribed inventories and our constraints concern physical cut counts. In particular, neither formulation subsumes the other merely by identifying the tile height with a cut. It does not determine how much of one optimal pairing can occur in another optimal pairing whose atoms live at a different scale. There are two further issues here: the two directions of shared edges must not reuse an ordinary endpoint, and an infinite construction must pair every endpoint to a finite partner. We address both issues by an explicit construction.

Our main conclusion is that there is an essentially exact answer for this particular common-edge problem. The residual crossing count is given, up to a uniform bounded error, by the absolute discrepancy at the \emph{next} actual run-length scale. Thus changing the choice of optimal partners cannot by itself remove that residual. The result is unconditional as a matching theorem, without a density, recurrence, or phase-distribution assumption.

All indices begin at zero. Define
\begin{equation}\label{eq:BD}
 B(n)=\sum_{0\le i<n}K_i,\qquad D(n)=2B(n)-3n .
\end{equation}
The self-run identity is
\begin{equation}\label{eq:run}
 K_{B(i)+j}=1+(i\bmod 2),\qquad 0\le j<K_i.
\end{equation}
When a matching is said to be cut-optimal, the meaning is pointwise optimality at every cut in its own coordinate, not merely optimality of one sum of crossing counts. The complete definitions are given in Section~\ref{sec:inventories}.

\section{The two inventories}\label{sec:inventories}

Let a raw cut \(n\) separate the indices less than \(n\) from the remaining indices. A letter at \(i\) has sign
\(\sigma_i=2K_i-3\).
Define the pair coordinates
\begin{equation}\label{eq:em}
 d(t)=\frac{D(2t)}2,\qquad m(t)=D(B(2t)),\qquad
 e(t)=m(t)-3d(t).
\end{equation}
These are integers. The raw pair at index \(t\) is one of
\(\A=11,\ \BB=12,\ \C=21,\ \DD=22\).
If its two letters are \(u,v\), the signed discrepancy increment on its literal run-length image is \(v-u\), by \eqref{eq:run}, and \(d(t+1)-d(t)=u+v-3\). Hence
\begin{equation}\label{eq:increments}
\begin{array}{c|rrrr}
 \text{pair}&\A&\BB&\C&\DD\\ \hline
 D(2t+2)-D(2t)&-2&0&0&2\\
 e(t+1)-e(t)&3&1&-1&-3
\end{array}
\end{equation}
where the second line follows from \(v-u-3(u+v-3)=9-4u-2v\).
At pair \(t\) introduce exactly \(|e(t+1)-e(t)|\) distinct atoms, of the sign of that increment.

Colour the atoms by the integers crossed by the walk \(e\), modulo \(3\): for an upward step use the levels from \(e(t)\) to \(e(t+1)-1\), and for a downward step use the levels from \(e(t+1)\) to \(e(t)-1\). Each crossed level counts once with the sign of the step. For \(c\in\{0,1,2\}\), let \(e_c(t)\) be the signed number of atoms of colour \(c\) in pairs strictly before \(t\).
A fixed integer level has net signed crossings determined just by the two endpoints of the walk. Consequently
\begin{equation}\label{eq:rotor}
 \sum_{c=0}^2e_c(t)=e(t),\qquad
 |e_c(t)-e(t)/3|\le1,\qquad
 |e_c(t)-e_{c'}(t)|\le1,\qquad
 \sum_{c=0}^2|e_c(t)|=|e(t)|.
\end{equation}
In particular, the three colour prefixes have the same weak sign. A pure pair \(\A\) or \(\DD\) has one atom of each colour; a mixed pair \(\BB\) or \(\C\) has just one atom.

The ordinary inventory has two sectors, distinguished by the value of \(\sigma_i(-1)^i\). Write their signed prefix counts as
\begin{align}
 b_0(n)&=\#\{i<n:i\ {\rm even},K_i=2\}
       -\#\{i<n:i\ {\rm odd},K_i=1\}, \notag\\
 b_1(n)&=\#\{i<n:i\ {\rm odd},K_i=2\}
       -\#\{i<n:i\ {\rm even},K_i=1\}. \label{eq:sectors}
\end{align}
They satisfy
\begin{equation}\label{eq:sectorstock}
 b_0(n)+b_1(n)=D(n),\quad b_0(n)-b_1(n)=n\bmod 2,\quad
 b_0(2t)=b_1(2t)=d(t).
\end{equation}
Thus their absolute values sum to \(|D(n)|\). An opposite-sign ordinary edge has odd length if and only if both endpoints belong to the same sector.

For any two chosen colours, name them \(0,1\) in the chosen order, and associate their atoms at pure pairs with raw positions as follows:
\[
 \begin{array}{c|cc}
 &\text{colour }0\text{ in sector }0&\text{colour }1\text{ in sector }1\\ \hline
 \A\text{ at }t&2t+1&2t\\
 \DD\text{ at }t&2t&2t+1 .
 \end{array}
\]
No mixed atom and no atom of the third colour is associated with a raw letter. This map is injective on the indicated atoms. It reverses signs, by \eqref{eq:increments}. In particular, a pure opposite-sign edge of a chosen colour has an actual ordinary opposite-sign edge as its image.

\begin{definition}\label{def:matching}
A matching is a partition into pairs of opposite-sign atoms, with both endpoints real on the infinite ray. For a finite prefix, add at its final cut just the necessary number of opposite-sign terminal atoms, so that all original atoms are matched. In the coloured inventory matches must preserve colour, including terminal atoms. In the ordinary odd-real-length model, each sector receives its own terminal atoms, labelled by that sector at the common final coordinate. Real ordinary endpoints must lie in the same sector (equivalently, the real--real edge has odd length); their terminal partners preserve the virtual sector label but are not constrained by positional parity. In the unrestricted ordinary model no sector constraint is imposed. The cut-optimality condition is that the crossing count is the absolute value of the relevant total signed prefix at each cut. When preserving sectors or colours, the corresponding condition is applied in each sector or colour. Terminal atoms are never identified or shared. A shared edge is a real edge of a chosen colour between two pure pairs whose two associated ordinary positions are partners in the ordinary matching.
\end{definition}

For the ordinary inventory, an edge crossing cut \(n\) has exactly one earlier endpoint; for the coloured inventory at pair cut \(t\), an edge crosses if one atom is in a pair before \(t\) and the other is not. The sign of the earlier endpoint, summed over crossing edges, gives the signed prefix. Therefore the crossing count is always at least its absolute value. The two sides of a shared edge have opposite signed contributions in the respective inventories at every corresponding even cut.

For a finite prefix, causal matching within a sector or colour realizes its absolute signed prefix at every cut: on reading a new sign, match it to the oldest waiting opposite sign if there is one, and otherwise leave it waiting. At the final cut, the unpaired signs are joined to terminal atoms. In the infinite case this same rule produces a complete matching whenever both signs occur infinitely often. In either case all waiting signs at a cut have the same sign, and their number is the absolute prefix count. The equal-sign relations in \eqref{eq:rotor} and \eqref{eq:sectorstock} show that sectorwise or colourwise optima are also global optima for their respective inventories. A finite ordinary prefix of length \(N\), for example, has minimum total length \(\sum_{n=1}^N|D(n)|\), including the terminal edges.

We use the following residual criterion repeatedly.
\begin{lemma}[Prescribing part of an optimal matching]\label{lem:residual}
In one signed inventory, prescribe disjoint opposite-sign edges among its real atoms. Suppose that at every cut their crossings all have the sign of its signed prefix \(b\), and their number is at most \(|b|\). In a finite prefix they extend to a cut-optimal matching. On the infinite ray the same conclusion holds if the atoms left after the prescription still have infinitely many signs of each kind.
\end{lemma}
\begin{proof}
Remove the endpoints of the prescribed edges. At any cut, the residual signed prefix is \(b\) minus the signed crossing sum of the prescribed edges. Its sign is unchanged or becomes zero. The causal matching of the residual atoms has crossings equal to its absolute prefix count. In the finite case the total signed sum is unchanged by removing opposite pairs, so the terminal demands are unchanged. In the infinite case, infinitely many later opposite signs consume any given waiting atom: it has finitely many older predecessors. Adding the prescribed edges back gives equality at every cut.
\end{proof}

\section{A pointwise greatest finite profile}\label{sec:finite}

Fix an even raw prefix \(N=2T\), a chosen colour \(c\), and a direction \(s\in\{-1,1\}\). The direction of a proposed shared edge means the sign of its earlier coloured atom. Let \(a_i\) be the indicator of an associated pure atom of colour \(c\) and sign \(s\) at raw position \(i\), and let \(z_i\) indicate an associated pure atom of colour \(c\) and sign \(-s\), for \(0\le i<N\). These indicators are disjoint. Define the nonnegative integer capacities
\begin{equation}\label{eq:capacity}
 C_n=
 \begin{cases}
 \min\{\pos{-s b_c(n)},\pos{s e_c(n/2)}\},&n\text{ even},\\
 \pos{-s b_c(n)},&n\text{ odd},
 \end{cases}
 \qquad C_0=C_N=0.
\end{equation}
The endpoint convention is necessary since shared edges have two real endpoints. The odd-cut constraint is an ordinary constraint only; it cannot be omitted. At an even cut, each shared edge crosses the corresponding colour cut and raw cut, since its endpoints are in two distinct pure pairs.

For raw cuts \(i,n\) put
\begin{equation}\label{eq:distance}
 \supply(i,n)=
 \begin{cases}
 \displaystyle\sum_{i\le r<n}a_r,&i\le n,\\
 \displaystyle\sum_{n\le r<i}z_r,&i\ge n .
 \end{cases}
\end{equation}

\begin{theorem}[Finite simultaneous optimum]\label{thm:finite}
For each of the four colour-direction choices, define \(q^*_n=\min_{0\le i\le N}(C_i+\supply(i,n))\). There is one pair of individually cut-optimal matchings on the prefix, of the ordinary odd-length model and the coloured model, such that the shared crossings of each choice have profile \(q^*\) at every raw cut. Each profile is the pointwise greatest achievable profile for its choice, among all such pairs of matchings. In particular, the same matchings maximize any nonnegative weighted sum of shared crossing counts over cuts.
\end{theorem}

\begin{proof}
First restrict to one choice. Necessarily the profile \(q\) of its shared real edges obeys
\begin{equation}\label{eq:ineq}
 q_0=q_N=0,\qquad
 0\le q_n\le C_n,\qquad -z_i\le q_{i+1}-q_i\le a_i .
\end{equation}
The one-step inequalities record whether a source is opened or a sink is used at the next raw position. Conversely, every integer profile satisfying \eqref{eq:ineq} can be realized by real edges in this choice: a positive increment opens the indicated source, a negative increment closes it against the oldest waiting source, and a zero increment uses neither. Nonnegativity and the endpoints ensure that this process is legal and closes all edges.

Summing the inequalities in either direction gives \(q_n\le C_i+\supply(i,n)\) for every \(i\). The proposed minimum \(q^*_n\) is integral, nonnegative, and at most \(C_n\). The two elementary inequalities
\[
 \supply(i,n+1)\le\supply(i,n)+a_n,\qquad
 \supply(i,n)\le\supply(i,n+1)+z_n
\]
hold for each \(i\), including \(i=n,n+1\). Taking the minima proves that \(q^*\) itself satisfies \eqref{eq:ineq}. This proves the greatest-profile assertion for one choice. Equivalently, the minimum can be evaluated by two passes,
\[
\begin{gathered}
 f_0=0,\quad f_{n+1}=\min(C_{n+1},f_n+a_n),\\
 h_N=0,\quad h_n=\min(C_n,h_{n+1}+z_n),\qquad
 q^*_n=\min(f_n,h_n).
 \end{gathered}
\]
These are the usual directed path bounds, with capacities given here by the two actual inventories.

We next show that the four choices are compatible. Within a colour, a position \(i\) with coloured sign \(s\) cannot be both the source of an edge in direction \(s\) and the sink of one in direction \(-s\). The former would require \(-s b_c(i+1)\ge1\), while the latter would require \(s b_c(i)\ge1\). But at this position the ordinary sign is \(-s\) and belongs to sector \(c\), so
\(s b_c(i+1)=s b_c(i)-1\ge0\), a contradiction. The two chosen colours have disjoint ordinary positions, and all colour atoms are separately distinct. This proves that the endpoint prescriptions in all four choices are disjoint.

At each raw cut of each sector only the permissible direction can have a positive capacity. The same assertion holds for the corresponding even cut of each chosen colour. Hence their combined prescriptions meet Lemma~\ref{lem:residual} in both inventories. Complete the ordinary and coloured matchings separately by that lemma. If another edge became shared as a result of the completions, its nonempty raw crossing interval would raise one of the already greatest profiles, which is impossible. Therefore each actual shared profile equals \(q^*\), and all four simultaneous maximality assertions hold.
\end{proof}

\begin{remark}
The finite optimizer is over cut-optimal ordinary matchings with odd real edge lengths. The formula is not a characterization of all shared profiles if other ordinary edges are allowed to have even lengths. The universal lower bound in Section~\ref{sec:defect} will have no odd-length restriction.
\end{remark}

\section{Uniform supply and interior saturation}\label{sec:supply}

The infinite construction will require lower bounds on the supply of real pure pairs in every sufficiently long interval, rather than just infinitely many occurrences of both kinds. We record a small self-contained finite calculation for this purpose. The long-word discrepancy estimate used afterwards is the uniform smooth-word estimate of Cassaigne and Henry \cite[Proposition 5.1]{cassaigneh}, which records the frequency bounds of Rao and Nilsson. In particular it concerns all sufficiently long finite smooth factors, not just initial prefixes.

\begin{lemma}[Pure-pair supply]\label{lem:pure}
For the actual pair word,
\begin{equation}\label{eq:pure}
 \#\{t\in[u,v):\text{pair }t=\A\}\ge\frac{v-u-82}{15},\qquad
 \#\{t\in[u,v):\text{pair }t=\DD\}\ge\frac{v-u-82}{16}.
\end{equation}
\end{lemma}
\begin{proof}
The proof is given in Appendix~\ref{app:pure}, by a complete depth-eight expansion of single literal pair cells. The two end cells of an arbitrary pair interval have total width at most \(82\), and all complete cells have the required relative supplies.
\end{proof}

Let
\[
 \alpha=\frac{18749}{12500},\qquad
 \beta=\frac{18751}{12500},\qquad
 \epsilon=\frac1{6250}.
\]
The result of \cite[Proposition~5.1]{cassaigneh}, using complement symmetry of finite smooth words and the fact that actual factors are smooth, implies that there is a uniform constant \(C\) such that, for \(v\ge u\),
\begin{align}
 |D(v)-D(u)|&\le\epsilon(v-u)+C, \notag\\
 B(v)-B(u)&\le\beta(v-u)+C . \label{eq:CH}
\end{align}
For short intervals, it suffices to enlarge \(C\); for all sufficiently long intervals, the bounds follow without such an adjustment. The corresponding lower bound for \(B(v)-B(u)\) is \(\alpha(v-u)-C\).

It follows from \eqref{eq:em} and \eqref{eq:CH} that
\begin{equation}\label{eq:ecut}
 |e(v)-e(u)|\le c_e(v-u)+C',\qquad
 c_e=2\epsilon(\beta+3/2) .
\end{equation}
Indeed the width of the raw image of \([2u,2v)\) is at most \(2\beta(v-u)+C\), and \(d(v)-d(u)=(D(2v)-D(2u))/2\).

For a chosen colour and direction, define at every raw cut the proxy
\begin{equation}\label{eq:proxy}
 p(n)=\min\{\pos{-s b_c(n)},\pos{s e_c(\lfloor n/2\rfloor)}\}.
\end{equation}
At even cuts it equals the natural joint capacity in \eqref{eq:capacity} (without the forced terminal condition). At odd cuts it is no greater than the ordinary capacity. The sector discrepancy differs from \(D(n)/2\) by at most \(1/2\), and \(e_c\) differs from \(e/3\) by at most one. The positive part and minimum are nonexpansive with respect to the maximum norm of their arguments. Thus there is a constant \(C_1\), uniform in colour and direction, such that
\begin{equation}\label{eq:lipschitz}
 |p(n)-p(v)|\le L|n-v|+C_1,\qquad
 L=\max\{\epsilon/2,c_e/6\}.
\end{equation}
Here \(p(0)=0\). By Lemma~\ref{lem:pure}, after discarding at most two incomplete end pairs of a raw interval, both source and sink counts in that interval of length \(w\) are at least
\begin{equation}\label{eq:supply}
 \kappa w-C_2,\qquad \kappa=\frac1{32}.
\end{equation}
The constant \(C_2\) is uniform, because a pure pair supplies exactly one associated position for each chosen colour. In particular \(\kappa>L\); indeed \(L<161/10^6\).

\begin{proposition}[Interior finite profile]\label{prop:interior}
For the finite problem of Theorem~\ref{thm:finite}, let
\(Z(n,N)=\sum_{n\le i<N}z_i\).
There is a uniform constant \(C_3\) such that at every even \(n<N\),
\begin{equation}\label{eq:finitebound}
 \min\{p(n),Z(n,N)\}-C_3
 \le q^*_n\le\min\{p(n),Z(n,N)\}.
\end{equation}
In particular \(q_n^*=p(n)+O(1)\), uniformly over even \(n\le97N/100\) and over the four choices.
\end{proposition}
\begin{proof}
Every nonterminal term \(C_i+\supply(i,n)\) in the minimum is bounded below by
\(p(n)+(\kappa-L)|i-n|-C_1-C_2\).
The term at \(i=N\) is exactly \(Z(n,N)\), and at \(i=n\) the capacity is \(p(n)\) for even \(n<N\). This proves \eqref{eq:finitebound}. Moreover \(p(n)\le\epsilon n/2+O(1)\) by \eqref{eq:sectorstock} and \eqref{eq:CH}, whereas \(Z(n,N)\ge\kappa(N-n)-C_2\). The strict inequality
\(3\kappa/100>97\epsilon/200\)
gives the last assertion, with a fixed bounded error.
\end{proof}

\section{A complete infinite joint matching}\label{sec:infinite}

An infinite limit of finite optimizers need not retain a finite partner for each endpoint. We therefore construct the infinite shared edges directly. In the infinite model use the natural capacities in \eqref{eq:capacity}, only with the initial condition \(C_0=0\).

\begin{theorem}[Infinite saturation]\label{thm:infinite}
There is one pair of complete infinite matchings, ordinary with odd real edge lengths and coloured with colour preservation, which are cut-optimal in their respective inventories. At every even raw cut, for every chosen colour and direction, its actual shared crossing count is between \(p(n)-C_4\) and \(p(n)\), for a constant \(C_4\) independent of \(n\).
\end{theorem}

\begin{proof}
Choose a sufficiently large even integer \(W\) and partition the whole raw ray into the blocks \([jW,(j+1)W)\), \(j\ge0\). In each block reserve from shared matching one actual pure \(\A\) and one actual pure \(\DD\) position of each chosen colour. These reservations are distinct across colours, by the association rule. For either direction, at least \(\kappa W-C_2-1\) sources and the same lower bound of sinks remain available in the block. By \(\kappa>L\), choose \(W\) so that
\[
 \kappa W-C_2-1> LW+C_1+2 .
\]
Choose an integer \(H\ge LW+C_1+2\).

For one choice of colour and direction prescribe its desired block-boundary stock by \(v_j=(p(jW)-H)_+\). Consecutive values differ by at most \(LW+C_1\), and \(v_0=0\). If at least one boundary stock of a block is positive, then at every cut in the block its natural capacity is at least \(\max(v_j,v_{j+1})+2\). This follows by applying \eqref{eq:lipschitz} from a boundary attaining the larger positive stock, and using \(H\ge LW+C_1+2\). For each block implement one of the following rules, using only actual available positions of the indicated kind.
\begin{itemize}
\item If both boundary stocks are zero, use no position.
\item If \(v_j=0<v_{j+1}\), open precisely \(v_{j+1}\) sources and use no sink.
\item If \(v_j>0=v_{j+1}\), use exactly \(v_j\) sinks and no source.
\item If \(v_j,v_{j+1}>0\), let \(\delta=v_{j+1}-v_j\). Open \(\delta_++1\) sources and use \((-\delta)_++1\) sinks.
\end{itemize}
The supply inequality provides all the required positions. Choose, for instance, the earliest available positions of each kind, and implement the selected events in their actual chronological order. In the last case the number of sinks is at most \(v_j\); this is immediate when \(\delta\ge0\), and follows from \(v_{j+1}\ge1\) when \(\delta<0\). Thus even if all sinks are encountered before the selected sources, the stock cannot become negative. In all cases the stock at the next boundary is exactly \(v_{j+1}\); at an intermediate cut its maximum is at most \(\max(v_j,v_{j+1})+1\). It therefore respects the natural capacity, at odd as well as even cuts.

Each opened source is paired to an actual subsequent selected sink, always taking the oldest waiting source first. To verify this, consider any source. If some later boundary stock is zero, the source has been closed by that boundary. Otherwise every later block with two positive boundary stocks has at least one closing event, and the source has only finitely many older sources. Infinitely many such events must close it. This proves finite pairing of every endpoint, not only a feasible infinite stock.

At each cut within a block the stock is at least \(\min(v_j,v_{j+1})-1\). Combining with \eqref{eq:lipschitz}, it is at least
\(p(n)-H-LW-C_1-1\).
At even cuts the upper bound is \(p(n)\).

Apply this procedure for all four choices. The no-double-use argument in Theorem~\ref{thm:finite} depends only on the adjacent ordinary sector stocks and their capacities, so it holds on the whole ray as well. The two colours have disjoint associated positions. Thus one joint prescription has been constructed with the claimed crossing bounds.

In every block, the reserved positions give unprescribed atoms of both signs for each chosen ordinary sector and colour. The third colour also has infinitely many signs of both kinds by Lemma~\ref{lem:pure}. We may complete both matchings by Lemma~\ref{lem:residual}, so every residual waiting endpoint also has a finite partner. Each completion preserves its own inventory's cut-optimality. Any additional shared edges can only increase the count up to the same capacity \(p(n)\), so the uniform lower bound survives. The proof constructs the same two matchings on the whole ray.
\end{proof}

\section{The exact unshared crossing obstruction}\label{sec:defect}

For two complete matchings, let \(J(t)\) count ordinary crossings at raw cut \(2t\) plus coloured crossings of the two chosen colours at pair cut \(t\), minus twice the number of shared real edges crossing these cuts. Thus a shared edge is removed from both crossing counts once. No third-colour crossing is included. The following lower bound applies even to ordinary matchings allowing even edge lengths, whether or not either matching is cut-optimal.

\begin{theorem}[Optimal joint defect]\label{thm:defect}
For any pair of matchings as above,
\begin{equation}\label{eq:universal}
 J(t)\ge \big|D(2t)+e_0(t)+e_1(t)\big|.
\end{equation}
For the single pair of complete infinite matchings of Theorem~\ref{thm:infinite},
\begin{equation}\label{eq:main}
 J(t)=\big|D(2t)+e_0(t)+e_1(t)\big|+O(1)
       =\frac23|D(B(2t))|+O(1)
\end{equation}
uniformly over every \(t\ge0\). Here the chosen names \(0,1\) denote any fixed pair of colours.
\end{theorem}
\begin{proof}
Each remaining crossing has the signed contribution of its earlier endpoint. The two signs of any shared edge sum to zero, so their removal changes no combined signed sum. That sum is \(D(2t)+e_0(t)+e_1(t)\), and the number of remaining crossings is at least its absolute value. This proves \eqref{eq:universal}, including finite prefixes under their separate terminal conventions.

In the infinite joint matching, sector \(c\) has exactly \(|d(t)|\) crossings and colour \(c\) has exactly \(|e_c(t)|\) crossings. At an even cut the sum of its two directional capacities is
\[
 M_c(t)=
 \begin{cases}
 \min(|d(t)|,|e_c(t)|),&d(t)e_c(t)\le0,\\
 0,&d(t)e_c(t)>0.
 \end{cases}
\]
Its shared count differs from \(M_c(t)\) by only a bounded error, by Theorem~\ref{thm:infinite}. The contribution to \(J(t)\) from that sector and colour is therefore
\[
 |d(t)|+|e_c(t)|-2M_c(t)+O(1)=|d(t)+e_c(t)|+O(1).
\]
Since \(e_0(t),e_1(t)\) are integers differing by at most one, \(d(t)+e_0(t)\) and \(d(t)+e_1(t)\) cannot have strictly opposite signs. Thus the sum of their absolute values equals the absolute value of their sum. Equation~\eqref{eq:rotor} now gives
\[
 2d(t)+e_0(t)+e_1(t)=2d(t)+\frac23 e(t)+O(1)
                   =\frac23 m(t)+O(1).
\]
This proves both assertions in \eqref{eq:main}.
\end{proof}

The theorem is an additive-sharp statement at every cut, achieved by one pair of infinite matchings; it is not a claim that the exact universal lower bound is attained with zero error at every cut. An analogous estimate holds in the fixed interior range of Proposition~\ref{prop:interior} for the finite optimizer. The exceptional terminal restriction in that proposition explains why a finite endpoint cannot simply be ignored.

\begin{corollary}[Ordinary unshared crossings]\label{cor:ordinary}
In the infinite joint matching, the ordinary crossing count at \(2t\) not shared with either chosen colour is
\[
 \frac23\min\{3|d(t)|,(\sgn(d(t))\,m(t))_+\}+O(1).
\]
\end{corollary}
\begin{proof}
If \(d(t)=0\) the ordinary count is zero. Otherwise the maximum shared count for colour \(c\) is
\(\min\{|d(t)|,(-\sgn(d(t))e_c(t))_+\}+O(1)\).
Use \(e_c(t)=m(t)/3-d(t)+O(1)\) from \eqref{eq:em} and \eqref{eq:rotor}, and subtract the sum of these two quantities from \(2|d(t)|\). The asserted identity follows by considering the three ranges of \(\sgn(d(t))m(t)\): nonpositive, between zero and \(3|d(t)|\), and at least \(3|d(t)|\).
\end{proof}

\begin{corollary}[A conditional retention obstruction]\label{cor:conditional}
Suppose that the limit \(D(n)/n\to m_0\) exists and is nonzero. If \(m_0>0\), every shared edge of any pair of individually cut-optimal ordinary odd-length and coloured matchings is confined to a fixed initial region, independent of the matching. If \(m_0<0\), then on a finite prefix of length \(2T\) their total shared ordinary length is at most
\[
 \frac23 m_0^2 T^2+o(T^2).
\]
Its ratio to the optimal total ordinary length is at most \(|m_0|/3+o(1)\).
\end{corollary}
\begin{proof}
By \eqref{eq:BD} and \eqref{eq:em},
\(d(t)/t\to m_0\) and
\(e(t)/t\to m_0^2\):
indeed \(B(2t)/(2t)\to(3+m_0)/2\) and
\(D(B(2t))/(2t)\to m_0(3+m_0)/2\).
Hence \(e_c(t)/t\to m_0^2/3\).
For a positive \(m_0\), the two signs are equal at every sufficiently late even cut, so no shared edge crosses it. Every real shared edge crosses an even cut between its two distinct pure pairs, proving the first assertion.

For a negative \(m_0\), the shared stock at even cuts is at most \(|e_0(t)|+|e_1(t)|\le 2|e(t)|/3+O(1)\). Its value at an adjacent odd cut differs by at most a bounded amount, since at most one associated ordinary position occurs at a given raw site. Summing over the cuts proves the stated length bound, because \(\sum_{t<T}|e(t)|=\frac12 m_0^2T^2+o(T^2)\). The ordinary optimal length is \(2|m_0|T^2+o(T^2)\) from the absolute prefix sum formula in Section~\ref{sec:inventories}. Division gives the last inequality.
\end{proof}

\begin{corollary}[What remains of the density problem]\label{cor:density}
The existence of a pair of matchings whose joint defect is \(o(t)\) is equivalent to \(D(n)=o(n)\) for the initialized Kolakoski sequence.
\end{corollary}
\begin{proof}
The forward implication follows from \eqref{eq:universal} and \eqref{eq:rotor}, which give \(|D(B(2t))|=o(t)\). The reverse implication follows by the construction \eqref{eq:main}. The cuts \(B(2t)\) are unbounded, have successive gaps between \(2\) and \(4\), and are comparable in size to \(t\). Since \(D\) is \(1\)-Lipschitz on integer cuts, \(D(B(2t))=o(t)\) is equivalent to \(D(n)=o(n)\).
\end{proof}

This equivalence identifies the remaining signed obstruction rather than resolving it. Optimizing the shared portion of the two inventories, even on the full actual ray, leaves precisely the next-scale discrepancy to within a bounded error. No assertion about the limiting frequency is used in the construction or obtained from it.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\appendix
\section{Literal pure-pair calculation}\label{app:pure}

We give the complete finite recurrence used in Lemma~\ref{lem:pure}. Define the increasing pair-boundary map
\(F(t)=\lceil B(2t)/2\rceil\).
It starts at zero and is strictly increasing, since every raw pair has total numerical length at least two. Let \(P_t\) denote the type of raw pair \(t\), and let \(r=B(2t)\bmod2\). The exact word of pair types in \([F(t),F(t+1))\) is \(S_r(P_t)\), where
\begin{equation}\label{eq:S}
\begin{array}{c|llll}
 &\A&\BB&\C&\DD\\ \hline
 S_0&\BB&\BB\C&\A\C&\A\DD\\
 S_1&\C&\DD&\BB&\BB\C .
\end{array}
\end{equation}
To see this, write \(P_t=(u,v)\); the two actual runs at its raw image are \(1^u2^v\). The left boundary \(2F(t)\) deletes the first \(1\) exactly when \(r=1\). The right boundary \(2F(t+1)\) adds the first letter \(1\) of the subsequent even run exactly when \(B(2t+2)\) is odd. Group the resulting even-length word into consecutive pairs. Substitution of the four possibilities for \(u,v\) gives \eqref{eq:S}. The phase at the next pair is \(r+(u+v)\bmod2\); it changes exactly for \(\BB,\C\).

For a word \(w=x_1\cdots x_\ell\) of pair types and starting bit \(b\), let \(\mathcal T_b(w)\) be the concatenation obtained by applying \eqref{eq:S} successively, with the bit propagated by the preceding rule. If \(w\) occupies an actual contiguous pair interval \([u,v)\), then \(\mathcal T_b(w)\) occupies the actual interval \([F(u),F(v))\), with \(b=B(2u)\bmod2\). In particular for any actual pair \(x\), its entire depth-eight descendant word is one of the words
\begin{equation}\label{eq:finitewords}
 W_0=x,\qquad W_{j+1}=\mathcal T_{b_j}(W_j),\quad
 0\le j<8,\qquad (b_0,\ldots,b_7)\in\{0,1\}^8.
\end{equation}
A phase bit is chosen at the left boundary of each row; the phases inside the row are not chosen independently. Enumerating all initial bit strings is a finite superset containing every actual descendant word.

The following table gives exact minima and maxima over the \(256\) strings for each single-letter starting type. For ease of reproducing the calculation, the entire recurrence is \eqref{eq:S} and \eqref{eq:finitewords}; at the final row take \(w=|W_8|\), \(a=\#_\A W_8\), \(b=\#_\DD W_8\), and the indicated integer minima:
\begin{center}
\begin{tabular}{c|rrrr}
initial type & \(\min w\)&\(\max w\)&\(\min(15a-w)\)&\(\min(16b-w)\)\\ \hline
\(\A\)&9&27&0&0\\
\(\BB\)&19&41&6&8\\
\(\C\)&13&32&0&0\\
\(\DD\)&28&41&10&12
\end{tabular}
\end{center}
For example, one may form the finite sets recursively by \(V_0(x)=\{x\}\), \(V_{j+1}(x)=\{\mathcal T_b(w):w\in V_j(x),\ b=0,1\}\); taking minima on \(V_8(x)\) computes exactly the same table even if duplicate output words are retained or discarded. All entries involve only finite integer operations on words of length at most \(41\) at the terminal row. The nonnegative two last columns establish the pure-pair ratios for all \(1024\) initial type and phase-string cases, with no distribution assumption.

Finally the depth-eight cells \([F^8(i),F^8(i+1))\) partition the whole pair ray, because \(F\) is strictly increasing and unbounded with \(F(0)=0\). Discard the two partial cells at the ends of \([u,v)\) if present; their combined width is at most \(82\). Summing the ratio bounds over the remaining cells proves \eqref{eq:pure}. In particular this calculation provides a uniform actual supply and is not an observation from a sampled Kolakoski prefix.

\end{document}